\documentclass[11pt,reqno]{amsart}
\usepackage[hmargin=1.12in,top=0.87in,bottom=0.97in,includehead,letterpaper]{geometry}
\usepackage{amssymb}
\newcommand{\ee}{\mathbf e}
\newcommand{\sw}{\mathbin{\triangleleft}}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{conjecture}{Conjecture}[section]
\newcommand{\sm}{\setminus}
\newcommand{\toall}{\Rightarrow}
\newcommand{\arcs}{A_0}

\begin{document}
\title[Spanning Eulerian subdigraphs avoiding prescribed arcs]{Spanning Eulerian subdigraphs avoiding prescribed arcs in semicomplete digraphs}
\author{Jun Yue}
\address{School of Mathematical Sciences, Tiangong University, Tianjin 300387, P.R. China}
\email{yuejun06@126.com}
\hypersetup{pdfauthor={Jun Yue},pdftitle={Spanning Eulerian subdigraphs avoiding prescribed arcs in semicomplete digraphs}}
\date{}
\subjclass[2020]{05C20, 05C45, 05C40, 05C85}
\keywords{Semicomplete digraph, arc-connectivity, spanning closed trail, Eulerian factor}
\begin{abstract}
A spanning Eulerian subdigraph is a weakly connected spanning subdigraph in which every vertex has equal indegree and outdegree.
Bang-Jensen, Havet and Yeo (J. Graph Theory, 2023) conjectured that for each integer $k\ge0$, every $(k+1)$-arc-strong semicomplete digraph has a spanning Eulerian subdigraph avoiding any $k$ prescribed arcs.
Bang-Jensen, D\'epr\'es and Yeo (Discrete Math., 2020) proved that the conclusion holds for $\lceil(6k+1)/5\rceil$-arc-strong semicomplete digraphs.
In this paper, we prove the conjecture and give an $O(n^4)$-time algorithm for finding such a subdigraph, where $n$ is the number of vertices.
The bound $k+1$ is best possible for every $k$.
\end{abstract}
\maketitle

\section{Introduction}
All digraphs in this paper are finite and loopless. We allow opposite arcs but no parallel arcs. A digraph is \emph{semicomplete} if every two distinct vertices are adjacent. A \emph{tournament} is a semicomplete digraph with no directed $2$-cycle. A digraph is \emph{balanced} if every vertex has equal indegree and outdegree, and \emph{Eulerian} if it is balanced and weakly connected. A digraph contains a spanning Eulerian subdigraph if and only if it contains a spanning closed trail.

For a positive integer $q$, a digraph is \emph{$q$-strong} if it has more than $q$ vertices and remains strongly connected after the deletion of any set of fewer than $q$ vertices. Fraisse and Thomassen~\cite{FT} proved that every $(k+1)$-strong tournament has a Hamiltonian cycle avoiding any $k$ prescribed arcs. Li, Di, Zhang and Zhang~\cite{Li} extended this conclusion to $(k+2)$-strong semicomplete digraphs, confirming a conjecture of Bang-Jensen, Havet and Yeo~\cite{BHY}.

Bang-Jensen, Havet and Yeo~\cite{BHY} proposed the following analogue for spanning closed trails. They asked how much arc-connectivity suffices to avoid $k$ prescribed arcs in a semicomplete digraph. For $q\ge0$, a digraph $D$ of order at least two is \emph{$q$-arc-strong} if every nonempty proper subset of $V(D)$ sends at least $q$ arcs to its complement. The \emph{arc-connectivity} $\lambda(D)$ of $D$ is the largest such integer $q$. For each nonnegative integer $k$, let $f(k)$ be the least nonnegative integer $q$ such that $D-\arcs$ contains a spanning Eulerian subdigraph for every $q$-arc-strong semicomplete digraph $D$ and every set $\arcs\subseteq A(D)$ of $k$ arcs.

The lower bound $f(k)\ge k+1$ follows by considering the complete symmetric digraph on $k+1$ vertices when $k\ge1$. This digraph is $k$-arc-strong, but deleting all $k$ arcs leaving a fixed vertex leaves no spanning closed trail. For $k=0$, the tournament on two vertices gives $f(0)\ge1$. Bang-Jensen, Havet and Yeo~\cite{BHY} proved that $f(k)\le (k+1)^2/4+1$ and conjectured that the lower bound is attained.

\begin{conjecture}[{\cite{BHY}}]\label{conjmain}
For every nonnegative integer $k$, $f(k)=k+1$.
\end{conjecture}

Bang-Jensen, Havet and Yeo~\cite{BHY} verified the conjecture for $k\le3$. For general $k$, they established the conjectured conclusion when the underlying graph of $(V(D),\arcs)$ is a star forest. Bang-Jensen, D\'epr\'es and Yeo~\cite{BDY} proved that
\[
f(k)\le\left\lceil\frac{6k+1}{5}\right\rceil,
\]
which yields $f(4)=5$. Our first result settles Conjecture~\ref{conjmain}.

\begin{theorem}\label{main}
Let $k$ be a nonnegative integer and let $D$ be a $(k+1)$-arc-strong semicomplete digraph. For every set $\arcs\subseteq A(D)$ of $k$ arcs, $D-\arcs$ contains a spanning Eulerian subdigraph.
\end{theorem}

Bang-Jensen, Havet and Yeo also conjectured that the corresponding decision problem is tractable for fixed $k$ without any assumption on arc-connectivity.
\begin{conjecture}[{\cite{BHY}}]\label{conjdec}
For each fixed nonnegative integer $k$, the following problem can be solved in polynomial time. Given a semicomplete digraph $D$ and a set $\arcs\subseteq A(D)$ of $k$ arcs, decide whether $D-\arcs$ contains a spanning Eulerian subdigraph.
\end{conjecture}
Conjecture~\ref{conjdec} concerns arbitrary semicomplete digraphs. Under the arc-connectivity hypothesis of Theorem~\ref{main}, we can construct the required subdigraph in polynomial time even when $k$ is part of the input.

\begin{theorem}\label{alg}
Let $D$ and $\arcs$ be as in Theorem~\ref{main}, and let $n=|V(D)|$. Given $D$ and $\arcs$, one can find a spanning Eulerian subdigraph of $D-\arcs$ in $O(n^4)$ time.
\end{theorem}

For arbitrary digraphs, Chen and Lin~\cite{CL} gave a sufficient condition for the existence of a spanning closed trail. They proved that a digraph $G$ contains such a trail if
$\lambda(G)\ge\min\{\alpha(G),\alpha_2(G)-1\}$, where $\alpha(G)$ is the independence number and $\alpha_2(G)$ is the largest order of an induced subdigraph without a directed $2$-cycle.
To see why this criterion does not imply Theorem~\ref{main}, fix $k\ge1$ and take two disjoint $(k+1)$-arc-strong tournaments $T_1$ and $T_2$. Orient all edges between them from $T_1$ to $T_2$ except for $k+1$ edges, which we orient from $T_2$ to $T_1$. The resulting tournament $D$ has $\lambda(D)=k+1$, since every cut splitting either tournament has at least $k+1$ arcs in each direction. Delete $k$ of the arcs from $T_2$ to $T_1$. The resulting digraph $G$ satisfies
\[
\lambda(G)=1,\qquad \alpha(G)=2,\qquad \alpha_2(G)=|V(G)|.
\]
Indeed, only one arc from $T_2$ to $T_1$ remains, and $G$ is still strong. An independent set meets each tournament in at most one vertex, while the ends of any deleted arc form an independent pair. Finally, $G$ has no directed $2$-cycle.

The remainder of this paper is organized as follows. In Section~\ref{sec:factor}, we develop exchanges that preserve the degree conditions of an Eulerian factor. In Section~\ref{sec:pairs}, we use reachability in an auxiliary digraph to bound the number of nonadjacent pairs. Section~\ref{sec:proofs} combines these bounds with an outdegree count to prove Theorems~\ref{main} and~\ref{alg}.

\section{Eulerian factors and exchanges}\label{sec:factor}

Throughout the rest of the paper, $D$, $\arcs$ and $k$ are as in Theorem~\ref{main}. Put $G=D-\arcs$ and $n=|V(G)|$. Since $\lambda(G)\ge\lambda(D)-k\ge1$, $G$ is strong. An \emph{Eulerian factor} of $G$ is a spanning subdigraph $F$ such that $d_F^+(v)=d_F^-(v)\ge1$ for every $v\in V(G)$. Each weak component of $F$ is Eulerian and hence strong. We refer to these as the components of $F$ and denote their number by $p(F)$. Since $n\ge2$, it suffices to find an Eulerian factor $F$ with $p(F)=1$.

A vertex is \emph{universal} if it is adjacent to every other vertex. We use a universal vertex to distinguish one component of an Eulerian factor. When no such vertex exists, the following algorithmic form of Meyniel's theorem yields a Hamiltonian cycle in $G$. Here $d_J(v)=d_J^+(v)+d_J^-(v)$ denotes the total degree of $v$ in $J$.
\begin{theorem}[{\cite{Mey,TNS}}]\label{mey}
Let $J$ be a strong digraph of order $m\ge2$. If
\[
d_J(a)+d_J(b)\ge 2m-1
\]
for every pair of nonadjacent vertices $a,b$, then $J$ has a Hamiltonian cycle. Such a cycle can be found in $O(m^3)$ time.
\end{theorem}

\begin{lemma}\label{univ}
If $G$ has no universal vertex, then a Hamiltonian cycle of $G$ can be found in $O(n^3)$ time.
\end{lemma}
\begin{proof}
For each $v\in V(G)$, let $r(v)$ be the number of arcs of $\arcs$ incident with $v$. Since $v$ has a non-neighbor in $G$ and $D$ is semicomplete, $r(v)\ge1$. Thus $n\le\sum_{v\in V(G)}r(v)=2k$. If $x$ and $y$ are nonadjacent in $G$, then $r(x)+r(y)\le2k-(n-2)$, as each of the other $n-2$ vertices contributes at least one to the sum. Every vertex of $D$ has both indegree and outdegree at least $k+1$, so
\[
\begin{aligned}
d_G(x)+d_G(y)&=d_D(x)+d_D(y)-r(x)-r(y)\\
&\ge4(k+1)-2k+n-2\ge2n+2.
\end{aligned}
\]
The result follows from Theorem~\ref{mey}.
\end{proof}

It remains to consider the case in which $G$ has a universal vertex. We start with an Eulerian factor, whose existence is guaranteed by the following result.

\begin{lemma}[{\cite{BHY}}]\label{exist}
Let $k$ be a nonnegative integer. If $D$ is a $(k+1)$-arc-strong semicomplete digraph and $\arcs$ is any set of $k$ arcs of $D$, then $D-\arcs$ has an Eulerian factor.
\end{lemma}

\begin{lemma}\label{uniform}
Let $K$ be a component of an Eulerian factor $J$ of $G$, and let $v\in V(G)\sm V(K)$ be adjacent in $G$ to every vertex of $K$. If $v$ has both an in-neighbor and an out-neighbor in $K$, then $G$ has an Eulerian factor obtained from $J$ by merging $K$ with the component containing $v$.
\end{lemma}
\begin{proof}
If $va,av\in A(G)$ for some $a\in V(K)$, adding both arcs to $J$ preserves balance and merges $K$ with the component containing $v$. Otherwise the in-neighbors and out-neighbors of $v$ in $K$ form a partition of $V(K)$ into two nonempty sets. An Euler tour of $K$ therefore contains an arc $ab$ with $av,vb\in A(G)$. Replacing $ab$ on the tour by the path $avb$ preserves balance and joins the two components, since neither $av$ nor $vb$ belongs to $J$.
\end{proof}

Suppose, contrary to Theorem~\ref{main}, that $G$ has no spanning Eulerian subdigraph. By Lemma~\ref{univ}, we may fix a universal vertex $u$ of $G$. For each Eulerian factor $J$, denote the component containing $u$ by $K_u(J)$. Let $C(J)$ be the union of the vertex sets of the components other than $K_u(J)$ that contain an out-neighbor of $u$ in $G$.

By Lemma~\ref{exist}, there is an Eulerian factor $J$ with $p(J)$ minimum. Write $p=p(J)$. By assumption, $p\ge2$. If $C(J)=\varnothing$, reverse all arcs of $D$, $\arcs$ and $J$. Reversing all arcs preserves arc-connectivity and gives a bijection between the Eulerian factors of $G$ and those of its reverse, preserving the vertex sets of the components. Since $p\ge2$ and $u$ is universal, we now have $C(J)\ne\varnothing$. In this orientation choose a factor $F$ maximizing $|C(F)|$ among all factors with $p$ components. Put
\[
K_0=K_u(F),\qquad C=C(F),\qquad L=V(G)\sm C.
\]

For disjoint vertex sets $P,Q$, write $P\toall Q$ if $ab\in A(G)$ for all $a\in P$ and $b\in Q$, omitting braces around singletons. This notation allows arcs in the reverse direction. By Lemma~\ref{uniform} and the minimality of $p$, if $v$ lies outside a component $K$ of $F$ and is adjacent to every vertex of $K$, then all arcs between $v$ and $K$ have the same direction. In particular,

\[
C\ne\varnothing,\qquad u\toall C,\qquad L\sm V(K_0)\toall u.
\]

We adapt the alternating-path argument of Bang-Jensen, D\'epr\'es and Yeo~\cite{BDY} to a union of components of $F$. In each component $K$ of $F$, choose a spanning in-branching rooted at $u$ if $K=K_0$ and at an arbitrary vertex otherwise. Let $B$ be the union of these in-branchings and call its arcs \emph{tree arcs}. Each nonroot vertex has a unique outgoing tree arc, and following tree arcs leads to the root of its component. In particular, $d_B^+(v)\le1$ for every $v$.

Define the auxiliary digraph $R$ on $V(G)$ by
\[
A(R)=A^+\cup A^-,\quad A^+=A(G)\sm A(F),\quad
A^-=\{ab:ba\in A(F)\sm A(B)\}.
\]
For a directed path or cycle $P$ in $R$, label each step $ab$ positive if it is taken from $A^+$ and negative if it is taken from $A^-$. If $ab$ belongs to both sets, choose either label. The labels affect the exchange but not reachability in $R$. Put
\[
A_P^+=\{ab:ab\text{ is a positive step of }P\},\qquad
A_P^-=\{ba:ab\text{ is a negative step of }P\}.
\]
Switching along $P$ gives the spanning subdigraph $F\sw P$ with arc set
\[
A(F\sw P)=(A(F)\sm A_P^-)\cup A_P^+.
\]
The sets $A_P^+$ and $A_P^-$ are disjoint, and $A_P^-$ contains no tree arc. Thus $B$ is a spanning subdigraph of $F\sw P$.

For a spanning subdigraph $J$ of $G$, define $\partial J\in\mathbb Z^{V(G)}$ by $(\partial J)_v=d_J^+(v)-d_J^-(v)$, and write $\ee_v$ for the unit vector at $v$. Adding $ab$ or deleting $ba$ changes the degree difference vector by $\ee_a-\ee_b$. Summing over the steps of a path $P$ from $z$ to $x$ gives
\begin{equation}\label{balance}
\partial(F\sw P)=\partial F+\ee_z-\ee_x.
\end{equation}
For a cycle $Q$, the contributions cancel and $\partial(F\sw Q)=\partial F$.

\begin{lemma}\label{reach}
No directed cycle of $R$ meets two distinct components of $F$. Moreover, every vertex of $L$ reachable from $C$ in $R$ belongs to $V(K_0)\sm\{u\}$.
\end{lemma}
\begin{proof}
Let $Q$ be a directed cycle in $R$. The digraph $F\sw Q$ is balanced and contains $B$. Since each component of $F$ has at least two vertices, $B$ has no isolated vertices, so $F\sw Q$ is an Eulerian factor. Each component of $F$ remains weakly connected after the switch. Any step of $Q$ between distinct components would add an arc joining them, contradicting the minimality of $p$. In particular, no $z\in C$ reaches $u$ in $R$, since the positive step $uz$ would complete such a cycle. Every vertex of $L\sm V(K_0)$ has an arc to $u$ in $R$, so none is reachable from $C$.

\end{proof}

\begin{lemma}\label{path}
Let $z\in C$ and $x\in L$. If $x$ is reachable from $z$ in $R$, then $xz\notin A(G)$ and $yz\notin A(G)$ for every $yx\in A(F)$.
\end{lemma}
\begin{proof}
Let $P$ be a path from $z$ to $x$ in $R$. If $xz\in A(G)$, then $xz$ is a positive step joining distinct components of $F$, so $P$ together with $xz$ contradicts Lemma~\ref{reach}. Now let $yx\in A(F)$. By Lemma~\ref{reach}, $x$ and hence $y$ belong to $V(K_0)$. If $y\in V(P)$, apply the first assertion to the $z$--$y$ subpath of $P$. If $y\notin V(P)$ and $yx$ is not a tree arc, append the negative step $xy$ and apply the first assertion to the extended path.

It remains to consider $y\notin V(P)$ and $yx\in A(B)$. Suppose that $yz\in A(G)$ and put
\[
F'=(F\sw P)-yx+yz.
\]
Since $y$ and $z$ lie in different components of $F$, $yz\notin A(F)$. The switch affects neither $yx$ nor $yz$, as $y\notin V(P)$. By \eqref{balance},
\[
\partial F'=(\ee_z-\ee_x)-(\ee_y-\ee_x)+(\ee_y-\ee_z)=0.
\]

Deleting $yx$ splits the tree of $K_0$ into the subtree $T_y$ rooted at $y$ and a tree containing $x$ and $u$. Here $x\ne u$ by Lemma~\ref{reach}. The new arc $yz$ attaches $T_y$ to the tree containing $z$, even if $T_y$ consists only of $y$. Thus $F'$ has no isolated vertices and is a factor with at most $p$ components. Minimality gives $p(F')=p$. Hence the only two trees of $B-yx$ in the same component of $F'$ are $T_y$ and the tree containing $z$. This component does not contain $u$, and $uz\in A(G)$, so its entire vertex set lies in $C(F')$. All other components of $F$ contained in $C$ retain their vertex sets. Thus

\[
C(F')\supseteq C(F)\cup V(T_y),
\]
contrary to the maximality of $|C(F)|$, since $V(T_y)$ is a nonempty subset of $L$.
\end{proof}

\begin{lemma}\label{second}
Let $z\in C$, $x\in L$ and $zz'\in A(F)$. If $x$ is reachable from $z$ in $R[L\cup\{z\}]$, then $xz'\notin A(G)$ and $yz'\notin A(G)$ for every $yx\in A(F)$.
\end{lemma}
\begin{proof}
Let $P$ be a simple path from $z$ to $x$ in $R[L\cup\{z\}]$ and $K$ the component of $F$ containing $z$. Since $V(P)\cap C=\{z\}$, we have $z'\notin V(P)$ and the switch leaves every arc of $K$ intact. Deleting $zz'$ from an Euler tour of $K$ leaves a spanning trail from $z'$ to $z$, so $K-zz'$ is weakly connected even if $zz'$ is a tree arc. Suppose $xz'\in A(G)$. Then $J=(F\sw P)-zz'+xz'$ is well defined and

\[
\partial J=(\ee_z-\ee_x)-(\ee_z-\ee_{z'})+(\ee_x-\ee_{z'})=0.
\]
By Lemma~\ref{reach}, $x\in V(K_0)$. The arc $xz'$ joins $K-zz'$ to the in-branching of $K_0$, and all in-branchings other than that of $K$ remain intact. Thus $J$ is an Eulerian factor with fewer than $p$ components, a contradiction.

Now let $yx\in A(F)$. If $y$ lies on $P$, apply the first assertion to the $z$--$y$ subpath of $P$. Otherwise, if $yx$ is not a tree arc, append the negative step $xy$. This path still lies in $R[L\cup\{z\}]$ since $y\in V(K_0)\subseteq L$, so the first assertion again excludes $yz'$.

Finally suppose $y\notin V(P)$, $yx\in A(B)$ and $yz'\in A(G)$. Put
\[
F'=(F\sw P)-yx-zz'+yz'.
\]
Neither $y$ nor $z'$ lies on $P$, and $yz'$ joins distinct components of $F$. By \eqref{balance},
\[
\partial F'=(\ee_z-\ee_x)-(\ee_y-\ee_x)-(\ee_z-\ee_{z'})
+(\ee_y-\ee_{z'})=0.
\]
As in Lemma~\ref{path}, the tree of $K_0$ splits into $T_y$ and a tree containing the distinct vertices $x$ and $u$. The arc $yz'$ joins $T_y$ to the weakly connected subdigraph $K-zz'$. Thus $F'$ is a factor with at most $p$ components. By minimality, $p(F')=p$, so no other merger occurs. As in the proof of Lemma~\ref{path}, $uz\in A(G)$ now gives $C(F')\supseteq C(F)\cup V(T_y)$, contradicting the choice of $F$.

\end{proof}

\section{Missing pairs and reachability}\label{sec:pairs}

This section uses reachability in $R$ to derive lower bounds on the number of \emph{missing pairs} between $C$ and $L$. A missing pair is an unordered pair of distinct nonadjacent vertices of $G$. Since $D$ is semicomplete, each missing pair accounts for at least one deleted arc, and distinct pairs account for distinct arcs. Thus $G$ has at most $k$ missing pairs. For disjoint vertex sets $P$ and $Q$, write $m(P,Q)$ for the number of missing pairs between them and $e_J(P,Q)$ for the number of arcs from $P$ to $Q$ in a digraph $J$.

Let $\varnothing\ne U\subsetneq V(G)$ and put $\overline U=V(G)\sm U$. Each missing pair lying entirely on one side of the cut $(U,\overline U)$ accounts for a deleted arc that does not cross the cut. If there are at least $h$ such pairs, at most $k-h$ deleted arcs cross the cut. Since $D$ is $(k+1)$-arc-strong,
\begin{equation}\label{cut}
e_G(U,\overline U)\ge h+1
\quad\text{and}\quad e_G(\overline U,U)\ge h+1.
\end{equation}

Let $X$ be the set of vertices of $L$ reachable from $C$ in $R$, and put $Y=L\sm X$. We call an arc of $G$ from $C$ to $L$ a \emph{crossing arc}. Since no arc of $F$ joins $C$ and $L$, the arcs of $R$ from $C$ to $L$ are precisely the crossing arcs. Considering the last crossing arc on a path from $C$ to $L$ in $R$, we see that $X$ consists precisely of the vertices reachable in $R[L]$ from the heads of crossing arcs, including the heads themselves. Since $G$ is strong, $X\ne\varnothing$. Lemma~\ref{reach} gives $X\subseteq V(K_0)\sm\{u\}$, so $u\in Y$. By the definition of $X$,
\begin{equation}\label{closedX}
e_G(C,Y)=0\qquad\text{and}\qquad e_R(X,Y)=0.
\end{equation}

\begin{lemma}\label{X}
Every vertex of $X$ has a non-neighbor in $C$. In particular, $m(X,C)\ge |X|$.
\end{lemma}
\begin{proof}
Suppose that some $x_0\in X$ is adjacent to every vertex of $C$. By Lemma~\ref{uniform} and the minimality of $p$, we can write $C$ as the disjoint union of sets $P$ and $Q$ with $P\toall x_0\toall Q$, each a union of vertex sets of components of $F$. Choose a crossing arc $zb$ such that $b$ reaches $x_0$ in $R[L]$. If $x_0z\in A(G)$, this arc would complete a cycle in $R$ meeting two components of $F$, contrary to Lemma~\ref{reach}. Hence $z\in P$. Let $S=\{s\in L:P\toall s\}$ and let $U$ consist of all vertices reachable from $S$ in $R[Q\cup L]$, including $S$ itself. Then $x_0\in S\subseteq U$, and $Q\subseteq U$ since every arc from $x_0$ to $Q$ is a positive step. For $a\in P$ and $v\in U$, choose $s\in S$ from which $v$ is reachable in $R[Q\cup L]$. The positive step $as$ followed by an $s$--$v$ path in this subdigraph gives an $a$--$v$ path in $R$. An arc $va$ in $G$ would be a positive step closing a cycle through distinct components of $F$, contrary to Lemma~\ref{reach}. Hence $e_G(U,P)=0$.

Every arc of $G$ leaving $U$ therefore belongs to $F$, since a positive step from $U$ to $(Q\cup L)\sm U$ would contradict the definition of $U$. Put $\ell=e_G(U,\overline U)$. Since $F$ is balanced, exactly $\ell$ arcs of $F$ enter $U$. Each such arc $yx$ has both ends in $L$, since $Q\subseteq U$, $P\cap U=\varnothing$ and no arc of $F$ joins two of the sets $P,Q,L$. If $yx$ were not a tree arc, the negative step $xy$ would put $y$ in $U$. Thus all $\ell$ arcs of $F$ entering $U$ are tree arcs and have distinct tails, since $d_B^+(y)\le1$.

For each arc $yx$ of $F$ entering $U$, Lemma~\ref{path} excludes $ya$ for every $a\in P$, since $a$ reaches $x$. As $y\notin S$, some $a_y\in P$ satisfies $a_y y\notin A(G)$. The $\ell$ pairs $\{y,a_y\}$ are distinct and lie in $\overline U$. Since $x_0\in U$ and $\varnothing\ne P\subseteq\overline U$, \eqref{cut} gives $\ell\ge\ell+1$, a contradiction.
\end{proof}

\begin{lemma}\label{W}
Let $W$ be the set of tails of the arcs of $F$ from $Y$ to $X$. All these arcs belong to $B$, their tails are distinct, and
\[
|W|\ge m(X,C)+1\ge |X|+1.
\]
Let $zb$ be a crossing arc and $zz'\in A(F)$. If $yx\in A(F)$ with $y\in Y$ and $x$ reachable from $b$ in $R[L]$, then both $\{y,z\}$ and $\{y,z'\}$ are missing pairs. In particular, $m(W,C)\ge2|W|$.
\end{lemma}
\begin{proof}
An arc of $G$ from $X$ to $Y$ outside $F$ would give a positive step from $X$ to $Y$, and an arc of $F$ from $Y$ to $X$ outside $B$ would give a negative step in the same direction. Both are excluded by \eqref{closedX}. These tree arcs have distinct tails since $d_B^+(y)\le1$. As no factor arc joins $C$ and $L$, balance and \eqref{closedX} give
\[
e_G(\overline Y,Y)=e_G(X,Y)=e_F(X,Y)=e_F(Y,X)=|W|.
\]
Since every missing pair between $X$ and $C$ lies in $\overline Y$, applying \eqref{cut} to $Y$ gives $|W|\ge m(X,C)+1$. The second inequality follows from Lemma~\ref{X}.

Now let $zb$, $zz'$ and $yx$ be as in the statement. Prepending $zb$ to a $b$--$x$ path in $R[L]$ gives a $z$--$x$ path in $R[L\cup\{z\}]$. Lemmas~\ref{path} and~\ref{second} exclude $yz$ and $yz'$, respectively. Both $z$ and $z'$ lie in $C$, so \eqref{closedX} excludes the reverse arcs. For each $y\in W$, the head $x$ of its outgoing tree arc belongs to $X$, so such a crossing arc $zb$ exists. Choosing any out-neighbor $z'$ of $z$ in $F$ gives two distinct missing pairs incident with $y$. Since each pair has exactly one end in $W$, this yields $m(W,C)\ge2|W|$.

\end{proof}

\begin{lemma}\label{Z}
For every $z\in C$, some crossing arc has its tail reachable from $z$ in $R[C]$. Moreover, every $z\in C$ has a non-neighbor in $V(K_0)$, and hence $|C|\le k$.
\end{lemma}
\begin{proof}
Let $Z$ consist of the vertices of $C$ that reach the tail of a crossing arc in $R[C]$, allowing paths of length zero. For $z\in Z$, a path in $R[C]$ followed by a crossing arc reaches a vertex $x\in X\subseteq V(K_0)$. If $z$ were adjacent to all of $V(K_0)$, then $uz\in A(G)$ and the impossibility of merging the components of $u$ and $z$ by Lemma~\ref{uniform} would force $V(K_0)\toall z$. Then $xz$ would close a directed cycle in $R$ meeting two components of $F$, contrary to Lemma~\ref{reach}. Thus $m(Z,V(K_0))\ge |Z|$.

Suppose $H=C\sm Z$ is nonempty. No crossing arc has its tail in $H$, and no arc of $R[C]$ goes from $H$ to $Z$. Consequently every arc of $G$ from $H$ to $Z$ lies in $F$, and every factor arc from $Z$ to $H$ lies in $B$. Since $F$ is balanced and each vertex of $Z$ is the tail of at most one tree arc,
\[
e_G(H,\overline H)=e_F(H,Z)=e_F(Z,H)\le |Z|.
\]
The missing pairs between $Z$ and $V(K_0)$ lie in $\overline H$. Hence \eqref{cut} gives $e_G(H,\overline H)\ge |Z|+1$, a contradiction. We conclude that $C=Z$ and $|C|\le m(C,V(K_0))\le k$.
\end{proof}

Let $S_1,\ldots,S_t$ be the vertex sets of the terminal strong components of $R[X]$. Thus $t\ge1$ and no arc of $R[X]$ leaves any $S_i$. By Lemma~\ref{Z}, every vertex of $C$ reaches the head of a crossing arc in $R$. Each such head belongs to $X$ and reaches a terminal strong component of $R[X]$, since the condensation of $R[X]$ is acyclic. Consequently,
\begin{equation}\label{cover}
\text{each vertex of } C \text{ reaches some } S_i \text{ in } R.
\end{equation}
For each $i$ let $W_i$ be the set of vertices of $W$ whose outgoing tree arc ends in $S_i$. The sets $W_i$ are pairwise disjoint since $d_B^+(y)\le1$ for every $y\in W$. Put $w^*=\sum_i|W_i|$ and $c=|C|$.

\begin{lemma}\label{terminal}
For each $i$, there are two distinct vertices of $C$ with no neighbors in $W_i$. Moreover,
\[
2w^*+c-2t\le m(C,L)\le k.
\]
\end{lemma}
\begin{proof}
Fix $i$ and choose a crossing arc $z_i b_i$ such that $b_i$ reaches some vertex of $S_i$ in $R[L]$. Such an arc exists because $S_i\subseteq X$. As $R[S_i]$ is strong, $b_i$ reaches every vertex of $S_i$ in $R[L]$. Choose any $z_iz_i'\in A(F)$. For every $y\in W_i$ the head of its tree arc belongs to $S_i$, so Lemma~\ref{W} gives the two missing pairs $\{y,z_i\}$ and $\{y,z_i'\}$.

Put $T=\bigcup_{i=1}^t\{z_i,z_i'\}$. The disjointness of the $W_i$ gives $2w^*$ distinct missing pairs between $T$ and $L$, even if the same vertex of $C$ is chosen for several indices. By Lemma~\ref{Z}, every vertex of $C\sm T$ contributes a further missing pair with its other end in $V(K_0)\subseteq L$. Thus
\[
k\ge m(C,L)\ge 2w^*+c-|T|\ge 2w^*+c-2t.\qedhere
\]
\end{proof}

\section[Proofs of the main results]{\texorpdfstring{Proofs of Theorems~\ref{main} and~\ref{alg}}{Proofs of the main results}}\label{sec:proofs}

This section completes the proof of Theorem~\ref{main} and gives the algorithm of Theorem~\ref{alg}. Both proofs rely on an outdegree count at one vertex of each terminal strong component of $R[X]$. The key point is that the bounds from Section~\ref{sec:pairs} suffice for this count, even when $F$ is not extremal.

\begin{lemma}\label{count}
Let $F$ be an Eulerian factor of $G$ with $p(F)>1$, and let $u$ be a universal vertex with $C=C(F)\ne\varnothing$. Define $B,R,X,W,S_i$ and $W_i$ as in Sections~\ref{sec:factor} and~\ref{sec:pairs}. Put $w=|W|$, $c=|C|$ and $w^*=\sum_i|W_i|$. Suppose that
\begin{equation}\label{bounds}
w\ge |X|+1,\qquad m(W,C)\ge2w,\qquad c\le k,\qquad
2w^*+c-2t\le k.
\end{equation}
For each $i$, choose $v_i\in S_i$. Let $D_1,\ldots,D_t$ be pairwise disjoint sets with union $C$, allowing empty sets. Then $v_i z\in A(G)$ for some $i$ and some $z\in D_i$.
\end{lemma}
\begin{proof}
Put $s_i=|S_i|$, $a_i=|D_i|$ and $f_i=e_F(S_i,L\sm S_i)$. No arc of $R[X]$ leaves $S_i$, and \eqref{closedX} excludes arcs of $R$ from $X$ to $Y$. Hence no arc of $R[L]$ leaves $S_i$. Thus every arc of $G$ from $S_i$ to $L\sm S_i$ lies in $F$, and every factor arc entering $S_i$ is a tree arc. Since $F$ has no arcs between $C$ and $L$, exactly $f_i$ arcs of $F$ leave $S_i$ and, by balance, exactly $f_i$ enter it. Their tails belong to $(X\sm S_i)\cup W_i$. No two of these entering arcs have the same tail, even for different indices, since the $S_i$ are disjoint and $d_B^+(v)\le1$. Therefore
\begin{equation}\label{trees}
f_i\le |X|-s_i+|W_i|,\qquad \sum_i f_i\le |X|+w^*.
\end{equation}

Let $e_i$ be the number of arcs of $\arcs$ with tail $v_i$. The missing pairs between $W$ and $C$ account for at least $2w$ deleted arcs with neither endpoint in $X$. As the $v_i$ are distinct vertices of $X$,
\begin{equation}\label{deleted}
\sum_i e_i\le k-2w.
\end{equation}
Suppose that $v_i$ has no out-neighbor in $D_i$ for any $i$. In $G$, the vertex $v_i$ has at most $s_i-1$ out-neighbors in $S_i$, at most $c-a_i$ in $C$, and at most $f_i$ in $L\sm S_i$. Restoring the deleted arcs gives
\begin{equation}\label{degrees}
k+1\le d_D^+(v_i)=d_G^+(v_i)+e_i\le s_i-1+c-a_i+f_i+e_i.
\end{equation}

If $t=1$, then $a_1=c$. By \eqref{trees}--\eqref{degrees} and $|W_1|\le w$,
\[
k+1\le s_1-1+(|X|-s_1+w)+(k-2w)=k+|X|-w-1\le k-2,
\]
a contradiction.

For $t\ge2$, sum \eqref{degrees} and use $\sum_i s_i\le |X|$, $\sum_i a_i=c$, \eqref{trees} and \eqref{deleted} to obtain
\[
t(k+1)\le 2|X|-t+(t-1)c+w^*+k-2w.
\]
Let $r=k-c\ge0$. By \eqref{bounds}, $w^*\le t+r/2$ and $|X|-w\le-1$. Rearranging the preceding inequality gives
\[
2t\le2(|X|-w)+w^*-(t-1)r
\le 2(|X|-w)+t-\left(t-\tfrac32\right)r\le t-2,
\]
again a contradiction.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{main}]
For the extremal factor $F$ of Section~\ref{sec:factor}, Lemmas~\ref{W}--\ref{terminal} yield \eqref{bounds}. Choose $v_i\in S_i$ for each $i$. By \eqref{cover}, we may assign each $z\in C$ to one set $S_i$ that it reaches. Let $D_i$ consist of the vertices assigned to $S_i$. By Lemma~\ref{count}, $v_i z\in A(G)$ for some $z\in D_i$. Since $z$ reaches $v_i$ in $R$, the positive step $v_i z$ completes a cycle contradicting Lemma~\ref{reach}.
\end{proof}

To prove Theorem~\ref{alg}, we start with an arbitrary Eulerian factor and improve it by the exchanges of Section~\ref{sec:factor}. We use the following two results to construct the initial factor and to find the strong components of the auxiliary digraphs.

\begin{lemma}[{\cite{flow}}]\label{flowlemma}
In a network with nonnegative integer capacities and maximum flow value $M$, the augmenting path algorithm finds an integral maximum flow in at most $M$ augmentations, provided it starts with the zero flow and augments along each path by the minimum residual capacity on that path.
\end{lemma}

\begin{theorem}[{\cite{tarjan}}]\label{scc}
The strong components of a digraph with $n$ vertices and $m$ arcs can be found in $O(n+m)$ time.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{alg}]
We can identify a universal vertex in $O(n^2)$ time or determine that none exists. In the latter case Lemma~\ref{univ} gives a Hamiltonian cycle in $O(n^3)$ time. Henceforth fix a universal vertex $u$. We construct an initial Eulerian factor using a network with source $s_0$, sink $t_0$ and two vertices $v_{\rm in},v_{\rm out}$ for each $v\in V(G)$. Add the arcs

\[
s_0 v_{\rm out},\quad v_{\rm in}t_0,\quad v_{\rm in}v_{\rm out}
\qquad(v\in V(G))
\]
with capacities $1,1,n-2$, respectively. For each $ab\in A(G)$ add a unit-capacity arc $a_{\rm out}b_{\rm in}$.

An Eulerian factor $J$ gives a flow of value $n$. Saturate all arcs incident with $s_0$ or $t_0$, send one unit on the arcs representing $J$, and send $d_J^+(v)-1$ units on $v_{\rm in}v_{\rm out}$. This is feasible since $1\le d_J^+(v)=d_J^-(v)\le n-1$. Conversely, in an integral flow of value $n$ all arcs incident with $s_0$ or $t_0$ are saturated. By flow conservation, the arcs $ab$ for which $a_{\rm out}b_{\rm in}$ carries one unit form an Eulerian factor. At each vertex $v$, both degrees equal one plus the flow on $v_{\rm in}v_{\rm out}$. By Lemma~\ref{exist}, a flow of value $n$ exists. It is maximum since the total capacity of the arcs leaving $s_0$ is $n$. By Lemma~\ref{flowlemma}, at most $n$ augmentations suffice, each taking $O(n^2)$ time.

At the start of each round, let $F$ be the current factor. If $p(F)=1$, return $F$ in the original orientation. If $C(F)=\varnothing$, reverse all arcs of $D$, $\arcs$ and $F$, and update $G$ accordingly. Since $u$ is universal, we now have $C=C(F)\ne\varnothing$. Put $L=V(G)\sm C$. End the round as soon as we find an Eulerian factor $F'$ with $p(F')<p(F)$ or with $p(F')=p(F)$ and $C(F')\supsetneq C(F)$. In either case start the next round with $F'$.

First test whether Lemma~\ref{uniform} applies. For each vertex $v$ and each component $K$ of $F$ not containing $v$, check whether $v$ is adjacent to every vertex of $K$ and has both an in-neighbor and an out-neighbor in $K$. This takes $O(n)$ time per vertex. If a merger is possible, perform it, using an Euler tour if necessary. Otherwise construct $B$ by searching the reversed components of $F$, form $R$ and compute its strong components by Theorem~\ref{scc}. If a strong component of $R$ meets two components of $F$, it contains an arc joining distinct components of $F$. Find a path within the strong component from the head of this arc to its tail. Switching along the resulting cycle reduces $p(F)$. If neither test yields a merger, both conclusions of Lemma~\ref{reach} hold.

We next look for a path from $z\in C$ to $x\in L$ for which one of the arcs excluded by Lemma~\ref{path} or~\ref{second} is present. The corresponding exchange gives an Eulerian factor $F'$ with $p(F')\le p(F)$, since the connectivity arguments in those proofs do not require minimality. In the equality case, the component containing $z$ gains the nonempty subtree $T_y$ and still excludes $u$. As $uz\in A(G)$ and the other components in $C$ retain their vertex sets, $C(F')\supsetneq C(F)$. Thus one such path suffices to end the round. Find $X$ by a search in $R[L]$ starting simultaneously at the heads of all crossing arcs. At each root, store one crossing arc entering it. Each vertex reached inherits the arc stored at the root of its search tree.

If some $x_0\in X$ is adjacent to every vertex of $C$, construct $P,Q,S$ as in the proof of Lemma~\ref{X} for one such $x_0$. Find $U$ by a search in $R[Q\cup L]$ starting at all vertices of $S$. The proof of Lemma~\ref{X} shows that the $\ell=e_G(U,\overline U)$ arcs of $F$ entering $U$ are tree arcs with distinct tails. This part of the argument uses only the two preceding tests, since Lemma~\ref{reach} already excludes $x_0z$ for the recorded crossing arc with tail $z$. For each of these arcs $yx$, choose $a_y\in P$ with $a_y y\notin A(G)$. If every $ya_y$ were absent, the $\ell$ missing pairs in $\overline U$ would give $\ell\ge\ell+1$ by \eqref{cut}. Choose a tail $y$ with $ya_y\in A(G)$ and let $s\in S$ be the root of the search tree containing $x$. The arc $a_y s$ followed by the tree path from $s$ to $x$ gives the required violation of Lemma~\ref{path}.

We may now assume that every vertex of $X$ has a non-neighbor in $C$, so $m(X,C)\ge |X|$. The cut calculation in Lemma~\ref{W} gives $w=|W|\ge |X|+1$. The proof of Lemma~\ref{Z} uses only the absence of a merger and Lemma~\ref{reach}, so $c=|C|\le k$ and \eqref{cover} holds. Use Theorem~\ref{scc} to find the terminal strong components of $R[X]$. For each $y\in W$, let $x$ be the head of its outgoing tree arc. If $y\in W_i$, use the crossing arc recorded at a fixed representative of $S_i$, the same for every $y\in W_i$. Otherwise use the arc recorded at $x$. In either case the head $b$ of the chosen crossing arc $zb$ reaches $x$ in $R[L]$, by the strong connectivity of $R[S_i]$ in the first case and by construction in the second. For each distinct tail $z$ chosen above, fix one out-neighbor $z'$ in $F$. For each $y\in W$, test whether $yz$ or $yz'$ belongs to $A(G)$ for its assigned $z$. At the first successful test, find a path from $b$ to $x$ in $R[L]$ and prepend $zb$. This gives a violation of Lemma~\ref{path} or~\ref{second}, respectively.

If neither arc is present for any $y$, then \eqref{closedX} also excludes $zy$ and $z'y$. This gives two missing pairs for each $y\in W$, with the same two vertices of $C$ for all $y\in W_i$. The counts in Lemmas~\ref{W} and~\ref{terminal} now give the remaining inequalities in \eqref{bounds}. If none of the tests yielded an improvement, \eqref{cover} and \eqref{bounds} would therefore hold. As in the proof of Theorem~\ref{main}, Lemma~\ref{count} would yield a cycle in $R$ meeting two components of $F$, contrary to the strong component test. Thus every round improves the factor, and the algorithm need not compute the assignment used in the proof of Theorem~\ref{main}.

With adjacency matrices, constructing $B$ and $R$ takes $O(n^2)$ time, since the in-branchings are found in disjoint components. Each round uses only a constant number of further graph searches and strong component computations. Checking adjacency between $X$ and $C$ and constructing $P,Q,S$ take $O(n^2)$ time. For each of at most $n$ tree arcs entering $U$, at most $n$ tests suffice to find $a_y$. Recording crossing arcs, choosing out-neighbors and testing the selected pairs also take $O(n^2)$ time. Each round requires at most one path reconstruction and one exchange. The total time per round is therefore $O(n^2)$.

The integer potential
\[
\Psi(F)=(n+1)p(F)-|C(F)|
\]
decreases by at least one between consecutive rounds. A decrease in $p(F)$ reduces the first term by at least $n+1$, whereas $|C(F)|$ changes by at most $n$ even after reversal. If $p(F)$ is unchanged, then $|C(F)|$ strictly increases and no reversal is needed. Since $0\le\Psi(F)\le n(n+1)$, there are $O(n^2)$ rounds. Together with the $O(n^3)$ time for finding the initial factor, this gives a total running time of $O(n^4)$.
\end{proof}

\section*{Declaration of AI use}
During the preparation of this manuscript, the author used a large language model to assist with mathematical exploration, verification of arguments, organization, and language editing. The author takes responsibility for all mathematical statements, proofs, references, and the final text.

\end{document}